\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[letterpaper,textwidth=6in,textheight=8.7in,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{enumitem,needspace}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={The Existence of Models for Complete Consistent Theories},
 pdfauthor={Mitchell Spector},pdfsubject={Model theory and weak forms of choice}}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.15em,itemsep=2pt,topsep=4pt,parsep=0pt}
\newtheorem{main}{Theorem}

\newtheorem{unarymain}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}

\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\BPI}{\mathsf{BPI}}
\newcommand{\CME}{\mathsf{CME}}
\newcommand{\ME}{\mathsf{ME}}
\newcommand{\K}{\mathsf{K}}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\F}{\mathcal F}
\newcommand{\U}{\mathcal U}
\newcommand{\Eq}{\operatorname{Eq}}
\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\words}[1]{{#1}^{<\omega}}
\newcommand{\fin}[1]{[{#1}]^{<\omega}}
\newcommand{\pow}{\mathcal P}

\newcommand{\pair}[1]{\langle #1\rangle}
\begin{document}

\title[Models for Complete Consistent Theories]{The Existence of Models for\\ Complete Consistent Theories}
\author{Mitchell Spector}
\date{}
\begin{abstract}
We work in ZF without assuming the axiom of choice.
We first prove the equivalence of the Boolean prime ideal theorem
with the assertion that every complete consistent first-order theory
has a model. This equivalence holds even for languages of unary
predicates alone.

What then changes when we fix the language? For a monadic language, model
existence for complete consistent theories is equivalent to compactness
of the Cantor cube indexed by the unary predicates, regardless of the
constants. It is relatively consistent with ZF that in a language of
unary predicates alone every complete consistent theory has a model
although some consistent theory has none.

Suppose the only nonlogical symbols are constants. For each integer
$k\ge 2$, model existence for consistent theories containing the axiom
that there are exactly $k$ elements is equivalent to compactness of
the cube indexed by the constants. For arbitrary consistent theories
the equivalent condition is compactness of the space of equivalence
relations on the constants. The cube can be compact while this space
is not.

Now allow relations of positive arity as well as constants. If some
relation has arity at least two, model existence, with or without
completeness, is equivalent to compactness of the cube indexed by
all finite strings of nonlogical symbols.

Motivated by the forcing argument, we prove that over ZF the
Boolean prime ideal theorem is equivalent to the following transfer
principle. Suppose every countable model of a theory in a countable
language can be expanded by adding countably many relations so as
to satisfy a fixed set of axioms. Suppose further that in every
such expansion these axioms remain true when we restrict the new
relations to any elementary substructure of the original model.
Then every model of the theory admits such an expansion. We also
give a syntactic characterization of this restriction property in
ZF alone.
\end{abstract}
\maketitle
\vspace{-\baselineskip}

\section{Must a complete consistent theory have a model?}\label{sec:intro}

The Boolean prime ideal theorem ($\BPI$) is a weak form of the axiom
of choice. We begin with five of its equivalents over $\ZF$
\cite[Theorem~2.2]{JechAC}, \cite[\S 4]{Hodel}.

\begin{enumerate}
\item \emph{The Ultrafilter Theorem.} Every proper filter on a set $I$ extends
to an ultrafilter on $I$.
\item \emph{The Boolean Ultrafilter Theorem (strong form).} Every proper
filter on a Boolean algebra extends to an ultrafilter.
\item \emph{The Boolean Ultrafilter Theorem (weak form).} Every nontrivial
Boolean algebra has an ultrafilter.
\item \emph{Model existence.} Every consistent first-order theory has
a model.
\item \emph{Lindenbaum's lemma.} Every consistent first-order theory
can be extended to a complete consistent theory in the same language.
\end{enumerate}

In a Boolean algebra, taking complements element by element interchanges
filters with ideals and ultrafilters with prime ideals. Thus (ii) is
equivalent to the strong form of $\BPI$, which says that every proper
ideal is contained in a prime ideal. Similarly, (iii) is equivalent to
the weak form, which says that every nontrivial Boolean algebra has a
prime ideal. To obtain the strong form, apply the weak form to the
quotient by the given ideal and pull back the resulting prime ideal.

To prove (iv), one might first use (v) to complete the theory and
then construct a model of the resulting theory. Andreas Lietz
\cite{Lietz} asked whether this second step can be carried out in
$\ZF$ alone. The answer gives a sixth equivalent statement.

\begin{main}\label{thm:global}
The statement \textup{\textquotedblleft Every complete consistent
first-order theory has a model\textquotedblright} is equivalent over
$\ZF$ to the Ultrafilter Theorem.
\end{main}

I proved Theorem~\ref{thm:global} in June 2023 and posted it online
in answer to Lietz's question \cite{Spector}. Section~\ref{sec:original} follows that
original proof.

\Needspace{7\baselineskip}
If the theory is already complete, why should we need Lindenbaum's
lemma at all? The difficulty with the usual Henkin construction is
that adjoining constants as witnesses enlarges the language. The
original theory need not decide the new sentences.
Lietz gave a useful example. Suppose a family of nonempty finite sets
has no choice function. Take the complete theory of their disjoint
union, naming every element and giving each summand a unary predicate.
If we adjoin a witness for each predicate, a complete consistent
extension will decide which of the finitely many named elements
equals that witness. This would give a choice function. Yet the
original theory certainly has a model.

We work in $\ZF$ without the axiom of choice. Languages are sets and
need not be well-orderable.
Formulas are finitary, equality is logical, and structures have nonempty
set domains. Consistency means syntactic consistency in classical
first-order logic. A theory is complete if it proves or refutes every
sentence of its language. We may replace a theory by its deductive
closure. Countable sets include finite sets.

\section{Proof of Theorem A}\label{sec:original}

A \emph{filter} on a Boolean algebra $B$ is a subset $\F$ of $B$
containing $1$, closed under finite meets and upward closed in the
Boolean order. It is \emph{proper} if $0\notin\F$. A proper filter
$\F$ is an \emph{ultrafilter} if, for each $x\in B$, either $x\in\F$
or $x'\in\F$, where $x'$ denotes the complement of $x$. A filter on
a set $I$ is a filter on the Boolean algebra $\pow(I)$ of all subsets
of $I$. We write $+$ and $\cdot$ for join and meet.

The countable case of (ii) has a simple proof which does not use the
axiom of choice.

\begin{lemma}\label{lem:count}
Every proper filter on a countable Boolean algebra can be extended to
an ultrafilter.
\end{lemma}

\begin{proof}
Let $\F$ be a proper filter on a countable Boolean algebra $B$.
Then $1\ne 0$, so we can enumerate the nonzero members of $B$ as
$b_0,b_1,b_2,\ldots$, allowing repetitions.

Define $\mathcal E$ to be $\{x\in B:x'\notin\F\}$. Clearly
$\F\subseteq\mathcal E$ and $0\notin\mathcal E$.
Note that the complement of $\mathcal E$ is closed under join.
If $a$ and $b$ are not in $\mathcal E$, then $a'$ and $b'$ are in
$\F$, so their meet $a'\cdot b'$ is in $\F$, and it follows that
$a+b$ is not in $\mathcal E$.

Define a sequence of members of $B$ by induction. Put $u_0=1$ and
\[
 u_{n+1}=
 \begin{cases}
 u_n\cdot b_n &\text{if }u_n\cdot b_n\in\mathcal E,\\
 u_n\cdot b_n' &\text{otherwise}.
 \end{cases}
\]
By induction, each $u_n$ belongs to $\mathcal E$. Indeed, $1\in
\mathcal E$, and if $u_n\in\mathcal E$, then
\[
 (u_n\cdot b_n)+(u_n\cdot b_n')=u_n\in\mathcal E.
\]
At least one of the two summands must therefore be in $\mathcal E$.

So $u_0\ge u_1\ge u_2\ge\cdots$, and no $u_n$ is equal to $0$.
\Needspace{7\baselineskip}
It follows that
\[
 \U=\{x\in B:(\exists n<\omega)\ u_n\le x\}
\]
is a proper filter. If $x\ne 0$, take $n$ with $b_n=x$. Then
$u_{n+1}\le x$ or $u_{n+1}\le x'$, so $\U$ is an ultrafilter.
Finally, if $b_n\in\F$, then $(u_n\cdot b_n')'\ge b_n$ belongs to
$\F$. Thus the second alternative cannot belong to $\mathcal E$,
and $u_{n+1}\le b_n$. This proves $\F\subseteq\U$.
\end{proof}

\Needspace{7\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:global}]
The Ultrafilter Theorem implies first-order compactness
\cite[Theorem~2.2]{JechAC} and hence model existence for every
consistent theory \cite[\S 4]{Hodel}. This proves the implication
from right to left.

For the converse, assume that every complete consistent first-order
theory has a model. Let $D$ be a proper filter on a set $I$ and put
$S=\pow(I)$. We must extend $D$ to an ultrafilter. By
Lemma~\ref{lem:count} we may suppose that $S$ is infinite.

The proof of the converse has two parts. First suppose that $I,S,D$ belong to a
transitive set $M$ satisfying enough of $\ZF$ for the main argument.
Once we have seen which axioms are needed, we shall specify a finite
fragment of $\ZF$ that suffices and obtain $M$ by reflection.

\subsection*{Part 1. The main argument}
On a first reading it may help to think of $M$ as satisfying all
of $\ZF$. We make no assumption about the existence of a transitive
set model of $\ZF$.

Consider the partial ordering $\PP$ of all finite sequences of
pairwise distinct members of $S$, ordered by extension, with longer
sequences stronger. This partial ordering belongs to $M$, and forcing
with it over $M$ would add an enumeration of $S$. We will consider
this notion of forcing over $M$, but we will not actually pass to a
generic extension $M[G]$.

In $V$, let the language $L$ consist of a two-place relation symbol
$\in$ and a constant symbol $\hat c$ for each $c\in M$. We read
$\hat c$ as the canonical name $\check c$ in the forcing language.
Every sentence of $L$ is thus a sentence about the hypothetical
extension $M[G]$. There is no symbol for the generic filter.

Let $T$ be the theory of all sentences in the language $L$ that
are forced to be true by the empty condition in $\PP$ over $M$.
In symbols,
\[
 T=\{\varphi\in\operatorname{Sent}(L):\emptyset\Vdash_M\varphi\}.
\]
We form $T$ in $V$. The empty condition forces the premises of any
finite proof from $T$ to hold in one structure. Thus $T$ is consistent
by soundness, as we verify in Part~2.

We claim that $T$ is complete. Suppose the empty condition leaves
a sentence $\varphi$ undecided. The conditions deciding $\varphi$ are
dense, so by the density lemma they cannot all agree. Thus for some $p,q\in\PP$,
\[
 p\Vdash_M\varphi
 \qquad\text{and}\qquad
 q\Vdash_M\neg\varphi .
\]
We can assume that $p$ and $q$ are of the same length, by extending
the shorter one if necessary. We can find an automorphism in $M$ of
$\PP$ mapping $p$ to $q$. Indeed, the map $p(i)\mapsto q(i)$ is a
bijection of two finite sets. Extend it to a permutation of their
union, fix all remaining members of $S$, and apply the permutation
term by term to sequences. This requires no choice.

We shall require that this automorphism and its inverse act on the
names in $M$. The induced map therefore permutes the
entire set of names over which the quantifiers range, and it fixes
each $\check c$. By invariance of forcing,
$p\Vdash_M\varphi$ if and only if $q\Vdash_M\varphi$, contradicting
our assumption.

So $T$ is complete and consistent. It follows from our hypothesis that
$T$ has a model $\M'$ in $V$, with domain $M'$ and membership
relation $E$, possibly not well founded.

Recall that $\hat S$ names the power set of $I$ in the ground model.
The empty condition forces that there is a one-to-one function mapping
$\omega$ onto $\hat S$. Indeed, for each $n<\omega$ the sequences
of length at least $n$ are dense, and for each $X\in S$ the sequences
having $X$ in their range are dense. The union of an $M$-generic filter $G$ gives the required bijection in $M[G]$.

The empty condition also forces that $\hat S$ is a Boolean algebra
of subsets of $\hat I$ under union, intersection, and complementation
relative to $\hat I$, and that $\hat D$ is a proper filter on this
algebra. These assertions concern the old sets and their old
operations. No assertion that $\hat S$ is still the full power set
of $\hat I$ is needed. By Lemma~\ref{lem:count}, the empty condition
therefore forces that there is an ultrafilter on $\hat S$ extending
$\hat D$.

All these sentences are satisfied by $\M'$. So there is some $U\in M'$
which, according to $\M'$, is an ultrafilter on $\hat S$ extending
$\hat D$. Finally, in $V$, put
\[
 \U=\{X\subseteq I:\M'\models\hat X\in U\}.
\]
Here $U$ is used as a parameter. To verify this last step, let
$S^*=\{z\in M':z\,E\,(\hat S)^{\M'}\}$ and set
$j(X)=(\hat X)^{\M'}$ for $X\subseteq I$. Since $\hat X\in\hat S$
is forced by the empty condition, $j$ maps $S$ into $S^*$. For
each $X,Y\subseteq I$ the identities
\[
 \widehat{X\cap Y}=\hat X\cap\hat Y,\qquad
 \widehat{I\setminus X}=\hat I\setminus\hat X
\]
hold in $\M'$, since the empty condition forces them. Also $\hat I$
and $\widehat\emptyset$ are the top and bottom elements of the
internal algebra, and $\M'\models\hat X\in\hat D$ whenever $X\in D$.
Thus $j$ is a Boolean homomorphism into $S^*$ with its operations
as interpreted in $\M'$. On this algebra $\{z\in M':z\,E\,U\}$ is
an ultrafilter, and $\U$ is its inverse image under $j$. Hence $\U$
is an ultrafilter on $I$ extending $D$. This reasoning does not
require that every element of $S^*$ be named or that $E$ be well
founded.

\Needspace{9\baselineskip}
\subsection*{Part 2. The finite fragment of ZF}
How can a finite fragment suffice when $T$ has sentences of unbounded
complexity? We form $T$ in $V$. In $M$ one forcing assertion suffices.

Let $\theta(I,S,D)$ say that there is a bijection of $\omega$ onto
$S$, that $S$ is a Boolean algebra of subsets of $I$ on which $D$
is a proper filter, and that some ultrafilter on $S$ extends $D$.
For $S=\pow(I)$ infinite and $D$ a proper filter on $I$, $\ZF$ proves
\[
 \emptyset\Vdash_{\PP}\theta(\check I,\check S,\check D).
\]
The generic enumeration makes the old $S$ countable, so
Lemma~\ref{lem:count} applies.

Fix a proof in $\ZF$ of this assertion with $I,S,D$ universally
quantified. Fix also proofs in $\ZF$ that $\PP$ and the automorphisms
of Part~1 and their inverses exist, and that the usual recursion
clauses hold for names, canonical names, the action of automorphisms
on names, and atomic forcing.

Let $\Gamma$ consist of the axioms of $\ZF$ used in these finitely
many proofs, including the instances of Separation and Replacement.
Thus $\Gamma$ is finite and independent of $I,S,D$.

By reflection \cite[Theorem~12.14]{JechST} choose a limit ordinal
$\alpha>\omega$ such that $M=V_\alpha$ contains $I,S,D$ and
satisfies $\Gamma$. Then $M$ computes $S$ and $\PP$ correctly.
Canonical names and actions on names are absolute by induction on
rank. Let $N$ be the set of $\PP$-names in $M$. Applying this to an
automorphism $\pi\in M$ of $\PP$ and its inverse gives
$\widetilde\pi[N]=N$.

Define $\Vdash_M$ in $V$ by recursion on ranks for atomic formulas
and then on formulas, with quantifiers ranging over $N$. For example,
$p$ forces an existential assertion just when below each $q\le p$
some $r\le q$ forces an instance with a name in $N$. This defines
one relation on formula codes in $V$ without a truth predicate in $M$.

For $\theta$ the external recursion agrees with the computation
in $M$. The atomic clauses agree by induction on rank, since $M$
contains all conditions and subnames. Induction on the subformulas
of $\theta$ now suffices, since both computations use exactly the
names in $N$ at quantifiers. Thus $M\models\Gamma$ gives
$\theta(\hat I,\hat S,\hat D)\in T$.

\Needspace{12\baselineskip}
To justify the uses of soundness and density above, consider the same
forcing $\PP$ over $V$. A filter $G$ generic over $V$ is also generic
over $M$. In the forcing language over $V$ put
\[
 \dot N=\{\pair{\tau,\emptyset}:\tau\in N\}.
\]
Use $\dot N$ as the domain of an $L$-structure $\dot{\mathcal N}$
with actual membership and with $\hat c$ interpreted by $\check c$.
To name the relation, for each $\tau\in N$ and $\pair{\rho,p}\in\tau$
include, with condition $p$, the standard name for the ordered pair
of the values of $\rho$ and $\tau$. Thus the structure in the extension
is $M[G]$ with its old elements named.
For each sentence $\sigma$ of $L$,
\[
 p\Vdash_M\sigma\quad\Longleftrightarrow\quad
 p\Vdash^{V}_{\PP}(\dot{\mathcal N}\models\check\sigma).
\]
This follows by induction on formulas, allowing parameters named by
members of $N$. The atomic clauses agree since $N$ is closed under
subnames. At the existential step, if a condition forces
$\rho\in\dot N$, then densely below it a condition forces $\rho=\tau$
for some $\tau\in N$. Thus the two existential clauses agree as well.

We may now apply soundness in this set structure and the density lemma
for forcing over $V$. Moreover, its domain is transitive and contains
each $c\in M$. The Boolean identities used in the proof are therefore
forced by the empty condition, by absoluteness for bounded formulas.

Thus reflection supplies the $M$ required in Part~1, completing
the proof in $\ZF$.
\end{proof}

\Needspace{14\baselineskip}
\section{A language of unary predicates}\label{sec:unary}

Consider the last step of the main argument in Section~\ref{sec:original}.
For each $X\subseteq I$, the only question we asked about the
witness $U$ was whether $\hat X\in U$. With $X$ fixed, this is a
unary condition on $U$. We can use these conditions as our predicates
and let the variables range just over the possible witnesses.

\begin{unarymain}\label{thm:unary}
The assertion that every complete consistent first-order theory in a
language consisting entirely of unary predicates has a model is
equivalent over $\ZF$ to the Ultrafilter Theorem.
\end{unarymain}

\begin{proof}
One implication follows from Theorem~\ref{thm:global}. For the
converse assume model existence only in the languages indicated.
Take $I,D,S$ as before, again disposing of finite $S$ by
Lemma~\ref{lem:count}. With $M$ as in Part~2 of Section~\ref{sec:original},
repeat the main argument up to the construction of the complete
consistent theory $T$. We have not yet used model existence.

Let $W(u)$ be the formula of $L$ saying that $u$ is an ultrafilter
on $\hat S$ extending $\hat D$. The forcing argument in
Section~\ref{sec:original} gives $(\exists u\,W(u))\in T$.
Let $L_{\mathrm u}$ have just one unary predicate $P_X$ for each $X\in S$,
and no constants. Translate formulas of $L_{\mathrm u}$ into $L$ by
\[
 (P_X(v))^*=(\hat X\in v),\qquad
 (\exists v\,\varphi)^*=\exists v\,(W(v)\wedge\varphi^*).
\]
Leave equality unchanged and commute the translation with the
Boolean connectives, treating $\forall$ as an abbreviation by means
of $\neg$ and $\exists$. Use fresh bound variables to avoid capture.
Put
\[
 T_{\mathrm u}=\{\sigma\in\operatorname{Sent}(L_{\mathrm u}):\sigma^*\in T\}.
\]
Since $T$ decides $\sigma^*$ and the translation commutes with
negation, $T_{\mathrm u}$ is complete. For consistency, use the
structure $\dot{\mathcal N}$ of Section~\ref{sec:original}. The empty
condition forces that its elements satisfying $W$ form a nonempty
domain. Interpret $P_X$ on this domain by membership of $\hat X$.
By induction on formulas, $\sigma$ holds in the resulting unary
structure exactly when $\sigma^*$ holds in the original structure.
Thus the empty condition forces every finite subset of $T_{\mathrm u}$
to hold in one structure. Soundness gives consistency before we have
asked for a model in $V$.

Now apply the hypothesis to $T_{\mathrm u}$. Let $\A$ be a model in $V$
and take any $a\in A$. The universal closures of the following
formulas belong to $T_{\mathrm u}$ for $X,Y\subseteq I$,
\[
 \begin{aligned}
 &P_I(v),\\
 &P_{I\setminus X}(v)\ \leftrightarrow\ \neg P_X(v),\\
 &P_{X\cap Y}(v)\ \leftrightarrow\ (P_X(v)\wedge P_Y(v)).
 \end{aligned}
\]
Also $\forall v\,P_X(v)$ belongs to $T_{\mathrm u}$ for every $X\in D$.
It follows that
\[
 \{X\subseteq I:\A\models P_X(a)\}
\]
is an ultrafilter on $I$ extending $D$.
\end{proof}

In Theorem~\ref{thm:global} we first obtain a model of $T$ and then
find a witness in that model. In Theorem~\ref{thm:unary} we restrict
the quantifiers \emph{before} asking for a model. Every element of the
resulting model serves as a witness.

\Needspace{7\baselineskip}
\subsection*{The set of all witnesses}
The unary proof has another useful formulation. In the extension we
can define the structure whose elements are all the witnesses directly
from the original data. In this formulation we can dispense with $M$
and the language of set theory.

From here on we use set forcing over $V$ (see \cite{Grigorieff}).
References to $V[G]$ are forcing notation, with $G$ generic over $V$
for the specified partial order. A partial order $\PP$ with greatest
element $1$ is \emph{weakly homogeneous} if for any $p,q\in\PP$ some
automorphism sends $p$ to a condition compatible with $q$.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:decides}
Let $\PP$ be weakly homogeneous and let $L$ be a language in $V$.
Fix a formula $\Psi$ of set theory and a parameter $a\in V$.
Suppose $1$ forces that there is a unique $M$ satisfying
$\Psi(M,\check a)$ and that it is an $\check L$-structure. Then
\[
 T=\{\sigma\in\operatorname{Sent}(L):
  1\Vdash\forall M\,(\Psi(M,\check a)\ \longrightarrow\
                          M\models\check\sigma)\}
\]
is a complete consistent $L$-theory in $V$.
\end{lemma}
\begin{proof}
For each fixed $\Psi$ the displayed definition uses the forcing relation
for one formula. Satisfaction for set structures is a single definable
relation with the sentence code as an argument. Thus Separation gives
$T$ in $V$.

Every automorphism fixes the check names. By invariance of forcing,
conditions forcing opposite answers about $\sigma$ would yield compatible
conditions forcing opposite answers. The deciding conditions are dense
and all agree, so the density lemma gives the same decision at $1$.
Forced existence and uniqueness ensure
that a negative answer puts $\neg\sigma$ in $T$.

A proof of contradiction from $T$ would use only finitely many members
of $T$. The same finite proof would still be a proof in the extension,
where the structure satisfies those premises, contrary to soundness.
\end{proof}

The lemma is a scheme, one instance for each fixed definition $\Psi$. We never need to
select a name witnessing a general forced existential assertion. The
maximum principle for arbitrary forcing is equivalent to choice
\cite{Miller}. A related use of permutation invariance to produce a
complete theory occurs in Ryll-Nardzewski's infinitary example described
by Scott and Krauss \cite[pp.~236--237]{ScottKrauss}.

For a set $X$ use $\PP_X=\operatorname{Fn}(\omega,X,{<}\omega)$,
the finite partial functions from $\omega$ to $X$, ordered by reverse
inclusion. A finite permutation of $\omega$ can move the domain of one
condition off the domain of another, proving weak homogeneity. If
$X\ne\emptyset$, it is dense to put any given $n$ in the domain and
any given $x\in X$ in the range. Thus $\bigcup G$ maps $\omega$ onto
$X$. For $X=\emptyset$ the forcing is trivial.

For example, let $F$ be a proper filter on an arbitrary Boolean algebra
$B$. Force with $\PP_B$. In $V[G]$, let $\U$ be the set of all
ultrafilters on $B$ extending $F$. By Lemma~\ref{lem:count}, $\U$ is
nonempty. Give $\U$ the predicates
\[
 P_b(U)\quad\Longleftrightarrow\quad b\in U\qquad(b\in B).
\]
The enumeration of $B$ was used to prove nonemptiness. The structure
itself is defined from $B$ and $F$ alone, so Lemma~\ref{lem:decides}
applies. In any model $\A$ of the resulting theory, any $a\in A$ gives
an ultrafilter $\{b\in B:\A\models P_b(a)\}$ extending $F$, by the
same Boolean identities as in Theorem~\ref{thm:unary}. The advantage
of taking \emph{all} the witnesses is that selecting a particular one
in the extension could introduce a dependence on the generic filter.

\Needspace{10\baselineskip}
\subsection*{Another proof of Theorem~\ref{thm:global}}
We can also use Lemma~\ref{lem:decides} to keep the language of set
theory in the original proof and dispense with reflection. Take
$I,D,S$ as in Section~\ref{sec:original} and fix an ordinal
$\alpha>\operatorname{rank}(S)$. Force with $\PP_S$. In $V[G]$ use
the structure
\[
 \bigl(V_\alpha^{V[G]},\in,(c)_{c\in V_\alpha^V}\bigr).
\]
The domain is the rank segment of the extension, but we name only the
members of the old rank segment. These include $I,S,D$, since $I\in S$
and $D\subseteq S$. The old parameters $\alpha$ and $V_\alpha^V$
define this structure in the extension.

In $V[G]$ the old algebra $S$ is countable, so by Lemma~\ref{lem:count}
some ultrafilter $U\subseteq S$ extends $D$. Since
$\operatorname{rank}(U)\le\operatorname{rank}(S)$, $U$ belongs to the
displayed structure. That $U$ is an ultrafilter on $S$ extending $D$
can be expressed with bounded quantifiers, so the structure recognizes
this fact. Hence the theory given by Lemma~\ref{lem:decides} contains
the required existence sentence and the old Boolean identities.
Applying the model existence hypothesis and taking the inverse image
as in Section~\ref{sec:original} finishes the proof.

\section{Model existence in a fixed language}\label{sec:cubes}

Theorems~\ref{thm:global} and~\ref{thm:unary} allow the language to
vary. What happens if we prescribe the language in advance? Write
$\ME(L)$ for the assertion that every consistent $L$-theory has a
model and $\CME(L)$ for the corresponding assertion about complete
consistent $L$-theories.

For a set $X$, write $\K(X)$ for compactness of $2^X$ in the product
topology, with $2=\{0,1\}$ discrete. A bijection of index sets induces
a homeomorphism of the cubes, so $\K(X)$ depends only on the
cardinality of $X$. Write $\words X$ for the set of finite sequences
from $X$, including the empty sequence.

We allow constants in a \emph{relational} language. Its only other
nonlogical symbols are relation symbols of positive arity. The language
is \emph{monadic} if every relation symbol is unary.

\begin{main}\label{thm:local}
Let $L$ be a relational language with set $I$ of relation symbols and
set $C$ of constants. Put $J=I\sqcup C$. In $\ZF$ the following hold.
\begin{enumerate}
\item If $L$ is monadic, then $\CME(L)$ is equivalent to $\K(I)$.
\item If some relation symbol has arity at least two, then
$\CME(L)$, $\ME(L)$, and $\K(\words J)$ are equivalent.
\end{enumerate}
\end{main}

With one unary predicate and any set of constants the complete case
is provable in $\ZF$. With one binary relation and varying sets of
constants it already implies $\BPI$.

For nonempty well-orderable $J$, we have
$|\words J|=\max\{|J|,\aleph_0\}$ in $\ZF$. In general $|J|$
and $\aleph_0$ need not be comparable. Even when $\omega$ injects
into $J$, $\K(J)$ can hold while $\K(\words J)$ fails, as we shall
see in Section~\ref{sec:separation}.

We prove (i) in Section~\ref{sec:monadic} and (ii) in
Section~\ref{sec:binary}.

\subsection*{Finite conditions on a Cantor cube}
A \emph{pattern} on $X$ is a map $s:E\to 2$ with $E\in\fin X$.
A family $\F$ of forbidden patterns has solution set
\[
 \Sol_X(\F)=\{p\in 2^X:(\forall s\in\F)\ s\not\subseteq p\}.
\]
Call $\F$ \emph{finitely satisfiable} if every finite subfamily has a solution.
To impose a Boolean condition on finitely many coordinates, forbid
each assignment violating it.

The assertion $\K(X)$ says exactly that every finitely satisfiable
$\F$ has a solution. Indeed, $[s]=\{p\in 2^X:s\subseteq p\}$ ranges over a base
of clopen sets. An open cover can be refined by \emph{all} basic open
sets lying in some member of the cover. Passing back from a finite
subcover requires only finite choice, which is provable in $\ZF$.
Also $\K(X)$ implies $\K(Y)$ whenever $Y$ injects into $X$, by coordinate
projection and extension by zero. A finite product of compact spaces is
compact in $\ZF$, by the usual finite-subcover argument.

The equivalence between $\BPI$ and $\K(X)$ for all $X$ goes back to
Mycielski \cite{Mycielski}. For the forward implication, extend the
filter generated by the complements of $[s]$, $s\in\F$, to an
ultrafilter on $2^X$. Its decisions on the individual coordinates
give a point avoiding every forbidden pattern, by finite intersection.
Conversely, impose on $2^B$ the conditions that a map $B\to 2$ be a
Boolean homomorphism taking a given proper filter to $1$. For a finite
list of conditions apply Lemma~\ref{lem:count} to the restricted filter
on the finite subalgebra generated by the elements mentioned. Extend
the assignment by zero elsewhere. A solution of all the conditions
gives the desired ultrafilter.

\begin{lemma}\label{lem:henkin}
Let $L$ be any first-order language, with set $J$ of nonlogical symbols.
Then $\K(\words J)$ implies $\ME(L)$. For a countable language, every
consistent theory has a countable model in $\ZF$.
\end{lemma}
\begin{proof}
Given a consistent theory, add a fresh constant for nonemptiness.
At each of $\omega$ stages adjoin a distinct new constant $d_\varphi$
for every existential sentence $\exists v\,\varphi(v)$ of the current
language, together with the axiom
\[
 \exists v\,\varphi(v)\ \longrightarrow\ \varphi(d_\varphi).
\]
Use tagged codes containing the stage and the sentence. No choice of
names is involved. To see consistency at a stage it suffices to add any finite list of the
new axioms one at a time. If adding one caused a contradiction, the
preceding theory would prove both $\exists v\,\varphi(v)$ and
$\neg\varphi(d_\varphi)$. Freshness of $d_\varphi$ would then give
$\forall v\,\neg\varphi(v)$. Finiteness of proofs also gives consistency
at the union. Denote the resulting language
by $L^*$ and theory by $H$.

When $J\ne\emptyset$, $\operatorname{Sent}(L^*)$ injects into $\words J$.
Indeed, recursively expand the codes of all the new constants. A sentence
is now specified by a finite syntactic template coded by $k\in\omega$
and the string of $n$ original symbols filling its slots in order. Fix
one $j_0\in J$ and pad that string on the right with $j_0$ to length
$2^n(2k+1)$. The length recovers $n,k$. For $J=\emptyset$ we have a
countable language, treated below.

On the cube indexed by the sentences of $L^*$ require truth value $1$
for each member of $H$, opposite values for a sentence and its negation,
and forbid giving value $1$ to all members of any finite inconsistent
set. These conditions are finitely satisfiable. For the finitely many
sentences involved, successively adjoin a sentence or its negation to
$H$, preserving consistency. The resulting decisions give the required
finite assignment. Compactness yields a complete consistent extension
of $H$ by taking the sentences of value $1$.

In a countable language decide sentences in a fixed enumeration,
answering affirmatively whenever consistent. In either case the closed
terms modulo provable equality form a model, by induction on formulas
using the witness axioms at the existential step. For countably many
terms the quotient is countable, by taking least indices.
\end{proof}

\subsection*{Reading a solution from a model}
Which finite patterns will extend to solutions when we make $X$
countable? We can answer this question in $V$. Let $\F$ be finitely
satisfiable. Call $s$ \emph{viable} if for each finite
$\F_0\subseteq\F$ some $p\in\Sol_X(\F_0)$ extends $s$.
Every viable pattern extends to a viable pattern on any prescribed
larger finite domain. Otherwise each of the finitely many extensions
would have a finite obstruction, and their union would obstruct $s$.
For well-orderable $X$, extend a viable pattern by deciding the remaining
coordinates in a well-order, trying $0$ first and keeping all finite
restrictions viable. If both values failed, the two failures together
would involve only finitely many earlier coordinates, contradicting the
extension property on that finite set. Take unions at limits, since each
finite restriction has already occurred. The result avoids every forbidden
pattern. Starting with the empty pattern gives $\K(X)$.

Viability is absolute between $V$ and $V[G]$ for ground-model data.
Each test involves only the finitely many coordinates in $s$ and
$\F_0$, and forcing adds no finite subsets of old sets. Thus $\PP_X$
forces every viable pattern to extend to a solution.

\begin{prop}\label{prop:read}
Suppose $\F$ is a finitely satisfiable family on $X$. Fix a language
$L$, an $L$-formula $W(v)$ and a family of $L$-formulas $\theta_i(v)$
for $i\in X$, all in $V$ and with no other free variables.
Suppose $\PP,L,\Psi,a$ satisfy the hypotheses of
Lemma~\ref{lem:decides}. Suppose further that $1$ forces that in the
unique structure defined by $\Psi$ from $\check a$, $W$ is nonempty
and every $w$ satisfying $W$ gives a solution by the rule
\[
 p_w(i)=1\quad\Longleftrightarrow\quad\theta_i(w).
\]
Then $\CME(L)$ implies that $\F$ has a solution in $V$.
\end{prop}
\begin{proof}
The decided theory contains $\exists v\,W(v)$. For each $s\in\F$ it
also contains the sentence
\[
 \forall v\left(W(v)\longrightarrow
      \neg\bigwedge_{i\in\dom(s)}\theta_i(v)^{s(i)}\right),
\]
where $\theta^1=\theta$ and $\theta^0=\neg\theta$. Any ordering of
the finite conjunction works. We need no simultaneous choice of
orderings. In a model in $V$, any witness to $W$ now gives a solution.
\end{proof}

\Needspace{6\baselineskip}
\begin{cor}\label{cor:unary}
For a monadic language $L$ with predicate set $I$ and any set of
constants, $\CME(L)$ implies $\K(I)$.
\end{cor}
\begin{proof}
First suppose there are no constants. Given $\F$ on $I$ as above,
force with $\PP_I$ and in $V[G]$ take the nonempty structure
\[
 \Sol_I(\F)\times\omega,\qquad P_i(p,n)\ \Longleftrightarrow\ p(i)=1.
\]
Apply Proposition~\ref{prop:read} with $W(v)$ given by $v=v$ and
$\theta_i(v)$ by $P_i(v)$. By taking infinitely many copies we ensure
that every finite pattern realized at all is realized infinitely often.

Now suppose there are constants. To interpret even one of them in this
structure we would have to single out a solution. We give the
constants a point of their own.
If $I=\emptyset$ the cube is a singleton. Otherwise fix $i_0\in I$,
put $I'=I\setminus\{i_0\}$, and repeat the construction for $I'$.
Add a point at which all predicates are false and let every constant
denote it. Let $P_{i_0}$ hold precisely on the original domain. Taking
$W=P_{i_0}$ gives $\K(I')$, hence $\K(I)$ since $2^I$ is a union
of two copies of $2^{I'}$.
\end{proof}

\Needspace{10\baselineskip}
\section{Complete monadic theories}\label{sec:monadic}

Let the unary predicates be $P_i$ for $i\in I$. A pattern $s:E\to 2$
specifies the \emph{cell} of elements on which $P_i$ has truth value
$s(i)$ for $i\in E$. Write $[s]$ for the corresponding cylinder of
$2^I$, reserving the word cell for elements of a structure. We count
a cell by its size when finite and by $\infty$ otherwise. Thus
$\infty$ records all finite lower bounds, even for a set with no
countably infinite subset.

\begin{lemma}\label{lem:cells}
In a finite monadic language two structures are elementarily equivalent
if the full cells have the same counts, the constants have the same
equality pattern, and corresponding constants belong to corresponding
cells. Here full cells use all predicates of the finite language.
\end{lemma}
\begin{proof}
Start with the matching of the finitely many named elements.
Any finite partial bijection extending this matching and respecting
cells admits one more matched element on either side whenever required.
In a finite cell the numbers of unused elements agree, and in an
infinite cell there is always an unused element. Induction on formulas
with matched parameters gives the assertion.
\end{proof}

This is the elementary cell-count argument for monadic logic with
equality (compare \cite[\S 3.2]{Carreiro}). It is also a consequence
of Behmann's counting normal form \cite[\S 20]{Behmann}, as stated
in \cite[Theorem~2]{Wernhard}. We use only the existence of each
finite extension of a given matching.

\subsection*{A description without forcing}
In the constant-free construction of Corollary~\ref{cor:unary}, the
theory decided by the collapse can also be obtained directly in $V$.
For each finite $E\subseteq I$ let $H_E$ consist of the viable patterns
on $E$. Take $\M_E$ with domain $H_E\times\omega$ and predicates for
$E$ read from the first coordinate. These domains are nonempty since
the empty pattern is viable. For $E\subseteq D$ finite, the restriction
map $H_D\to H_E$ is onto. Each full $E$-cell in the reduct of $\M_D$
is therefore empty or infinite exactly as in $\M_E$. It follows that
\[
 T_{\F}=\bigcup_{E\in\fin I}\Th(\M_E)
\]
is a complete consistent theory. Indeed, the theories agree on overlaps
by Lemma~\ref{lem:cells}, and any finite proof uses only a finite
sublanguage.

Each $s\in\F$ is nonviable, as witnessed by $\{s\}$. Its cell is
therefore empty in $\M_{\dom(s)}$. Hence the predicate pattern of
any element of any model of $T_{\F}$ is a solution.

The same cell counts hold in the collapse extension by viability and
its absoluteness. This identifies $T_{\F}$ with the theory used in
the corollary. In particular the reversal in
Theorem~\ref{thm:unary}, and hence also that in
Theorem~\ref{thm:global}, can be proved without forcing. Apply the
construction to the finite conditions on $2^B$ for an ultrafilter
extending a given filter, as in Section~\ref{sec:cubes}.

We can also prove Corollary~\ref{cor:unary} without forcing when
there are constants. Assume $\CME(L)$. If $I=\emptyset$ there is
nothing to prove. Otherwise reserve $P_{i_0}$ as before and take a
finitely satisfiable $\F$ on $I'=I\setminus\{i_0\}$. For each finite $E\subseteq I'$ and each
finite set of constants, use $H_E\times\omega$ as above and add one
point at which all predicates are false. Let the constants denote this
point and let $P_{i_0}$ hold precisely on $H_E\times\omega$. Include
$P_{i_0}$ in every one of these finite languages. In passing to a
smaller language the extra point still forms a cell by itself, and the
other cells agree in count as before. By Lemma~\ref{lem:cells} the
union of the theories is again complete and consistent. By hypothesis
it has a model. In this model $P_{i_0}$ is nonempty and each of its
elements gives a solution. This proves $\K(I')$, hence $\K(I)$.

\Needspace{10\baselineskip}
\subsection*{A criterion for a single theory}
Fix a complete consistent monadic theory $T$, allowing arbitrary
constants. Let $n(s)\in\omega\cup\{\infty\}$ be the size of the cell
specified by $s$ according to $T$, as determined by the sentences
asserting at least $k$ distinct elements in it. This is unambiguous.
In any finite sublanguage, the restriction of the deductive closure of
$T$ is complete and consistent and has a model by
Lemma~\ref{lem:henkin}. In particular $n(\emptyset)>0$ and for every
finite $D\supseteq\dom(s)$,
\[
 n(s)=\sum_{\substack{t\in 2^D\\s\subseteq t}}n(t),
 \tag{1}\label{eq:sum}
\]
where a summand $\infty$ makes the sum infinite.

Put
\[
 K_T=\{p\in 2^I:(\forall E\in\fin I)\ n(p\res E)>0\}.
\]
These are the possible full predicate patterns as judged by finite tests.
The following criterion separates the problem of finding such patterns
from that of assigning them the right multiplicities.

\begin{prop}\label{prop:criterion}
In $\ZF$, $T$ has a model if and only if $K_T\cap[s]$ is nonempty for
every $s$ with $n(s)>0$.
\end{prop}
\begin{proof}
Necessity follows by taking the predicate pattern of any element in
the cell. Conversely, we can avoid choosing a point in each nonempty
$K_T\cap[s]$ by using \emph{all} the patterns in $K_T$. How often
should we realize a given $p$? Each realization lies in every cell
$p\res E$ for finite $E\subseteq I$. We shall give $p$ the largest
count these cells permit. Put
\[
 m(p)=\min_{E\in\fin I} n(p\res E)\qquad(p\in K_T).
\]
Each constant $c$ determines a pattern $p_c$ by the decisions of $T$
on $P_i(c)$. This pattern belongs to $K_T$. Identify $c$ and $d$
when $T\vdash c=d$, and let $D_p$ be the set of resulting classes
with pattern $p$. If $m(p)=k<\infty$, then $|D_p|\le k$. Otherwise
$k+1$ inequivalent constants would contradict the count on a finite
set of coordinates attaining the minimum.

Include all constant classes as elements of their indicated patterns.
For $m(p)=k<\infty$ add $k-|D_p|$ new copies of $p$. For
$m(p)=\infty$ add copies indexed by $\omega$. Use disjoint tags and
initial segments of $\omega$ for the new elements, so no choices
of representatives or enumerations of $D_p$ are needed. Interpret
each constant by its class and the predicates by the patterns.

We verify the counts. A cell of count zero is empty. For a positive
cell $s$, consider the number of positive subcells at each finite
refinement of its domain. If these numbers are unbounded, the
hypothesis gives arbitrarily many distinct patterns extending $s$.
Indeed, for each fixed refinement we need only finitely many witnesses,
one in each positive subcell. Equation~\eqref{eq:sum} gives
$n(s)=\infty$, so the count is correct.

Otherwise choose a finite refinement attaining the largest number of
positive subcells. Each such subcell $t$ has exactly one positive
extension on every further finite refinement. Indeed, each has at
least one by \eqref{eq:sum}, and a split would contradict maximality.
Thus exactly one $p\in K_T$ extends $t$. The positive extension always
has count $n(t)$. If $D=\dom(t)$, then for every finite $E\subseteq I$
\[
 n(p\res E)\ \ge\ n(p\res(E\cup D))=n(t).
\]
Equality holds for $E=D$, so $m(p)=n(t)$. Our construction therefore gives
the right count on $t$, and summing gives the right count on $s$.

Finally, fix a finite sublanguage and restrict the deductive closure
of $T$ to it. By Lemma~\ref{lem:cells} the reduct of our structure
is elementarily equivalent to a model of this restriction. Thus our
structure satisfies each sentence of $T$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:local}(i)]
Assume $\K(I)$. For $n(s)>0$, require a point of $[s]$ avoiding every
$[t]$ with $n(t)=0$. Any finite list of these requirements is soluble.
Refine to the union of the indicated domains, use \eqref{eq:sum} to
find a positive extension of $s$, and fill the remaining coordinates
with zeros. Compactness now gives a point of $K_T\cap[s]$.
Apply Proposition~\ref{prop:criterion}. The converse is
Corollary~\ref{cor:unary}.
\end{proof}

\section{One relation of higher arity}\label{sec:binary}

\begin{proof}[Proof of Theorem~\ref{thm:local}(ii)]
By Lemma~\ref{lem:henkin}, it suffices to derive $\K(\words J)$
from $\CME(L)$. In Corollary~\ref{cor:unary} we had a predicate for
each coordinate. Now the coordinates are finite strings of symbols
of $L$. How can we test each of them in $L$ itself?

Fix a symbol $R$ of arity $r\ge 2$. We shall use $R(x,y,\ldots,y)$
to represent membership with one extra loop. The loop marks the set
of all solutions. Each symbol will specify an element, and from
these elements we shall code finite strings by ordered pairs.

Code the symbols $j\in J$ by distinct sets
\[
 a_R=\emptyset,\qquad a_j=\{j\}\quad(j\ne R).
\]
Using Kuratowski pairs, define the code of a string recursively by
\[
 h(\emptyset)=\emptyset,\qquad h(j^\frown w)=\pair{a_j,h(w)}.
\]
Here $j^\frown w$ denotes prefixing a single symbol. Nonempty strings
have nonempty codes, and uniqueness of ordered pairs makes $h$ injective.

Let $X=\words J$ and let $\F$ be finitely satisfiable on $X$.
Force with $\PP_X$. In $V[G]$ form
\[
 S=\bigl\{\{h(w):w\in X,\ p(w)=1\}:p\in\Sol_X(\F)\bigr\}.
\]
The empty pattern is viable, so $S$ is nonempty. Let $D$ be the least
transitive set containing $S$, all the $a_j$, and all the $h(w)$
\emph{as elements}. On $D$ put
\[
 E(x,y)\quad\Longleftrightarrow\quad x\in y\ \text{ or }\ x=y=S.
\]
Interpret $R(x_1,\ldots,x_r)$ by $E(x_1,x_2)$. Each constant $c$
denotes $a_c$, and each remaining relation symbol $Q$ holds just on
the constant tuple with value $a_Q$. This specifies the structure
uniquely from ground-model parameters.

We detail the formulas of Proposition~\ref{prop:read}. Abbreviate
$R(x,y,\ldots,y)$ by $E(x,y)$ and $E(x,y)\wedge x\ne y$ by
$\epsilon(x,y)$. In the structure just defined, $\epsilon$ is actual
membership by Foundation. The only loop of $E$ is at $S$, so use
\[
 W(v)\ \equiv\ \exists z\,(E(z,z)\wedge\epsilon(v,z)).
\]
By transitivity of $D$, only $a_R$ has no $\epsilon$-predecessor.
For $Q\ne R$ the diagonal $Q(x,\ldots,x)$ defines $a_Q$, and the
constants name their own codes.

For each fixed $w$, form a formula $\eta_w(u)$ defining $h(w)$.
Begin with the formula for the empty set. At each step use the two
formulas for the letter and the tail to define their ordered pair.
Explicitly, the formula for $z=\{x,y\}$ says
\[
 \forall t\,(\epsilon(t,z)\leftrightarrow(t=x\vee t=y)).
\]
Use it also with $x=y$ and nest it to define
$\{\{x\},\{x,y\}\}$. Transitivity supplies the intermediate sets and
makes these tests exact. This is a recursion in $V$ on the length of
a finite string, taking fresh variables in increasing index order. Finally put
\[
 \theta_w(v)\ \equiv\ \exists u\,(\eta_w(u)\wedge\epsilon(u,v)).
\]
Each $v\in S$ is $\{h(t):t\in X,\ p(t)=1\}$ for some $p\in\Sol_X(\F)$.
Since $h$ is injective, $\theta_w(v)$ holds just when $p(w)=1$.
Proposition~\ref{prop:read} gives a solution in~$V$.
\end{proof}

There is no need to keep the codes for letters, strings and solutions
disjoint. For example, $a_R=h(\emptyset)$, and the solution constantly
zero, when it exists, has this same code. We need only distinguish
letters from one another and strings from one another.

The transitivity used here is a property of the set $D$ in the forcing
extension. The model obtained from $\CME(L)$ need have no such property.
For instance, we never ask that it recognize all the finite strings of
$V$ as precisely its own finite strings. Each forbidden pattern is
excluded by a single, externally specified first-order sentence.

\section{When does completeness matter?}\label{sec:separation}

By Theorem~\ref{thm:local}(ii), $\CME(L)$ and $\ME(L)$ are equivalent
as soon as the relational language $L$ has a relation symbol of arity
at least two. What happens in a monadic language?

\subsection*{Constants alone}
Let $L_C$ have equality and a set $C$ of constant symbols, with no
other nonlogical symbols. By Theorem~\ref{thm:local}(i), $\ZF$ proves
$\CME(L_C)$ for every $C$, since the cube indexed by the empty set
is a singleton. Once we drop completeness, the constants matter even
if we prescribe a universe of two elements.

For $1\le k<\omega$, let $\chi_k$ be the sentence asserting that there
are exactly $k$ elements. On a one-element domain there is just one
interpretation of the constants. It satisfies every consistent theory
containing $\chi_1$, as we see by considering one sentence at a time
together with $\chi_1$ in a finite language. What about larger finite domains?

\begin{prop}\label{prop:two}
Let $C$ be any set and fix $2\le k<\omega$. The following are
equivalent in $\ZF$.
\begin{enumerate}
\item The cube $2^C$ is compact.
\item Every consistent $L_C$-theory containing $\chi_k$ has a model.
\end{enumerate}
\end{prop}
\begin{proof}
Assume (i). On the domain $k=\{0,\ldots,k-1\}$ an interpretation
of the constants is just a point of $k^C$. Fix a surjection $2^k\to k$ with a right
inverse. Applying these two maps coordinatewise gives a continuous
surjection $(2^C)^k\cong(2^k)^C\to k^C$ and a right inverse.
Thus $k^C$ is compact as a continuous image of a finite product
of compact spaces.

Let $T$ be as in (ii). Each sentence of $T$ defines a clopen subset
of $k^C$, since its truth depends on only finitely many constants.
These sets have the finite intersection property. Indeed, take finitely
many sentences of $T$, including $\chi_k$. In the finite language
they use, they have a model by Lemma~\ref{lem:henkin}. Identify its
domain with $k$ and interpret all remaining constants by $0$.
Compactness gives an interpretation satisfying all of $T$.

Conversely, assume (ii). If $C=\emptyset$ there is nothing to prove.
Otherwise fix $d\in C$ and put $X=C\setminus\{d\}$. We use equality
with $d$ to represent the value $1$.

Let $\F$ be a finitely satisfiable family of forbidden patterns on $X$.
For each $s\in\F$ put into our theory the negation of
\[
 \bigwedge_{c\in\dom(s)}(c=d)^{s(c)},
\]
where the exponents $1$ and $0$ indicate affirmation and negation,
respectively. As in Proposition~\ref{prop:read}, use all orderings of
the conjuncts. Add $\chi_k$. For each finite part take a solution of
the finitely many patterns involved. On the domain $k$ assign $1$
to $d$ and the indicated values to the other constants. The remaining elements need no names. Thus the theory is
consistent. By (ii) it has a model $\A$. The point $p\in 2^X$ given by
\[
 p(c)=1\quad\Longleftrightarrow\quad \A\models c=d
\]
avoids every member of $\F$. This proves $\K(X)$, hence $\K(C)$
since $2^C$ is the union of two copies of $2^X$.
\end{proof}

Cowen \cite[Theorems~3.1--3.5]{Cowen}
treats systems of constraints on variables with finite ranges.
Keremedis \cite[Theorem~6(vi)--(vii)]{Keremedis} relates compactness
of $2^{\mathbb R}$ to propositional compactness for languages of size
at most $|\mathbb R|$. Here the set $C$ of constants is fixed throughout.

For each $C$, Proposition~\ref{prop:two} gives
$\ME(L_C)\Rightarrow\K(C)$. Letting $C$ vary, we see that
$\ME(L_C)$ for \emph{every} $C$ is equivalent over $\ZF$ to $\BPI$.
Indeed, compactness of all Cantor cubes implies $\BPI$, and $\BPI$
gives model existence in every language. Thus if $\BPI$ fails, there
is a set $C$ for which $\CME(L_C)$ holds and $\ME(L_C)$ fails.

\subsection*{Equality patterns}
For a fixed $C$, does $\K(C)$ suffice for $\ME(L_C)$? Suppose that
we have yet to decide how large a model to build. We can still ask
which constants are to name the same element. The answers give an
equivalence relation on $C$.

Let $\Eq(C)$ be the space of all equivalence relations on $C$,
regarded as a subspace of $2^{C\times C}$. A basic open set specifies, for finitely many
pairs of constants, whether the two constants are equivalent.
The subspace is closed, since a failure of reflexivity, symmetry or
transitivity is witnessed by at most three elements. Of course, we
cannot assume that the ambient cube is compact.

\begin{prop}\label{prop:equivalence}
For every $C$, the following are equivalent in $\ZF$.
\begin{enumerate}
\item $\Eq(C)$ is compact.
\item Every consistent $L_C$-theory has a model.
\end{enumerate}
\end{prop}
\begin{proof}
Assume (ii). Suppose a cover of $\Eq(C)$ by basic open sets has
no finite subcover. For each finite specification defining a member
of the cover, replace each positive answer by $c=d$ and each negative
answer by $c\ne d$. Put the negation of their conjunction into a
theory, using all orderings as before.

For any finite part of this theory take an equivalence relation $E$
outside the finitely many indicated open sets. Interpret the constants
by their classes in $C/E$, adding one extra point to ensure a nonempty
domain. This satisfies the finite part, so the theory is consistent.
By (ii) it has a model. Equality of the interpretations of the
constants now gives an equivalence relation outside every member
of the cover. This contradiction proves (i).

Conversely, assume (i). First we recover $\K(C)$. If $C\ne\emptyset$,
fix $d\in C$. The map
\[
 E\longmapsto [d]_E\setminus\{d\}
\]
is a continuous map of $\Eq(C)$ onto $2^{C\setminus\{d\}}$, where
we identify sets with their characteristic functions. Indeed, we
can put any prescribed subset together with $d$ in one class and
leave all other elements in singleton classes. Restoring the
coordinate $d$ gives $\K(C)$. The case $C=\emptyset$ is immediate.

Let $T$ be a consistent $L_C$-theory. If $T\cup\{\chi_k\}$ is
consistent for some positive integer $k$, Proposition~\ref{prop:two}
for $k\ge 2$ and the observation preceding it for $k=1$ give a model
of $T$. Otherwise $T\vdash\neg\chi_k$ for
every such $k$. We need only consider infinite structures.

For each $E\in\Eq(C)$ let $\M_E$ have domain $(C/E)\sqcup\omega$,
with each constant interpreted by its class. For a sentence $\sigma$,
put $U_\sigma=\{E\in\Eq(C):\M_E\models\sigma\}$. In an infinite
structure the truth of $\sigma$ depends only on the equality pattern
of the finitely many constants occurring in it. Indeed, apply
Lemma~\ref{lem:cells} in this finite language. There is just one
cell, and it is infinite. Thus $U_\sigma$ is clopen.

Take finitely many sentences of $T$ and adjoin all the sentences
$\neg\chi_k$, $k\ge 1$. The resulting theory is consistent and its
language can be taken to be finite. By Lemma~\ref{lem:henkin} it
has an infinite model. Interpret any unused constants by one fixed
element. The resulting equality pattern belongs to every $U_\sigma$
for the chosen sentences. By compactness some $E$ belongs to all
$U_\sigma$ for $\sigma\in T$. Then $\M_E\models T$.
\end{proof}

In fact the first half of the proof used only Boolean combinations
of equations between constants. Thus model existence for consistent
sets of these sentences already gives $\ME(L_C)$.

\subsection*{A separation with constants}
To see why $\K(C)$ need not suffice, give each element of a set $A$
a name and each unordered pair a name. Requiring the name of a pair
to denote one of its members will force any model to choose from
all the pairs. Write $[A]^n$ for the $n$-element subsets of $A$ and
put $C_A=[A]^1\cup[A]^2$.

\begin{lemma}\label{lem:atoms}
Relative to the consistency of $\ZF$, it is consistent with $\ZF$
that there is an infinite set $A$ such that $[A]^2$ has no choice
function and $\K(C_A)$ holds.
\end{lemma}

In the basic Fraenkel model the two factors of $2^{C_A}$ are compact
by Brunner \cite[Satz~2.7]{Brunner}, applied to $[A]^1$ and $[A]^2$.
See also Brunner, Howard and Rubin \cite[proof of Lemma~5 and remark
after Theorem~2]{BHR} for both ingredients, and Keremedis and Tachtsis
\cite[Remark~1]{KT} for $2^A$. The failure of choice for pairs holds
for every infinite amorphous set \cite[Theorem~3]{Truss}. Recall
that such a set cannot be partitioned into two infinite sets. We include a direct proof of the special
case we need.

\begin{proof}
Work in the basic Fraenkel model with an infinite set $A$ of atoms,
all permutations of $A$, and finite supports. The ambient universe
satisfies choice
\cite[Chapter~4]{JechAC}. A putative choice function on $[A]^2$
has a finite support. Interchange two atoms outside its support.
This fixes their pair and moves the chosen member, a contradiction.

Let $\F$ be a finitely satisfiable family of forbidden patterns on
$C_A$ in the permutation model, with finite support $E\subseteq A$.
Every finite subfamily in the ambient universe belongs to the
permutation model, which is closed under forming finite sets of its
elements. Thus $\F$ is finitely satisfiable in the ambient universe
and has a solution $p$ there by compactness.

How can we obtain a solution supported by $E$? Color each
$a\in A\setminus E$ by the vector
\[
 \bigl(p(\{a\}),\ (p(\{a,e\}))_{e\in E}\bigr).
\]
There are only finitely many colors. Take an infinite set of one
color. By Ramsey's theorem for pairs, it has an infinite subset $H$
on which $p(\{a,b\})$ is constant for distinct $a,b\in H$. Both
steps take place in the ambient universe.

Define $q$ to agree with $p$ on coordinates contained in $E$. For
a singleton outside $E$, or a pair meeting $E$ in one member, use
the corresponding entry of the common vector on $H$. For a pair
disjoint from $E$ use the common value on $[H]^2$. Then $q$ has
support $E$ and its entries are hereditarily symmetric, so $q$
belongs to the permutation model.

If $s\in\F$ were contained in $q$, let
$B=(\bigcup\dom(s))\setminus E$. Interchange the finitely many
atoms in $B$ with distinct atoms in $H\setminus B$. The resulting
permutation fixes $E$ pointwise and hence carries $s$ to a member
of $\F$. By construction this member is contained in $p$, a
contradiction.

Apply the Jech--Sochor embedding theorem
\cite[Theorem~6.1 and \S 6.3, Problem~1]{JechAC}. We transfer the
two assertions about the same infinite $A$ together. Only a fixed
finite number of iterated power sets over $A$ is needed. Indeed,
the coordinates are subsets of $A$, a choice function can be coded
by its graph from pairs to singletons, and a point of $2^{C_A}$ by
a subset of $C_A$. A pattern is coded by two disjoint finite subsets
of $C_A$. Families of patterns and their subfamilies take only
finitely many more levels. Finiteness of $Y$ can be tested by
requiring every nonempty family of subsets of $Y$ to have an
inclusion-maximal member. For infinite $Y$, its finite subsets
witness failure of this condition. The embedding identifies the
entire corresponding levels of the two models, so universal
quantification over families is preserved as well. The usual relative
consistency construction starts from the consistency of $\ZF$, using
the constructible universe for choice.
\end{proof}

\begin{prop}\label{prop:separateconstants}
If $\ZF$ is consistent, it is consistent with $\ZF$ that for some
set $C$ the cube $2^C$ is compact but $\Eq(C)$ is not. In the same
language $L_C$, every consistent theory containing $\chi_k$ for some
positive integer $k$ has a model, yet some consistent theory has none.
\end{prop}
\begin{proof}
Take $A$ as in Lemma~\ref{lem:atoms} and let $C=C_A$. The assertion
about prescribed finite sizes follows from Proposition~\ref{prop:two}
and the observation preceding it.

Write $d_a$ for the constant indexed by $\{a\}$ and $e_{\{a,b\}}$
for the one indexed by $\{a,b\}$. For every ordered pair of
distinct elements $a,b$ of $A$ take the two sentences
\[
 d_a\ne d_b,\qquad
 e_{\{a,b\}}=d_a\ \lor\ e_{\{a,b\}}=d_b.
\]
Using both orders avoids choosing an ordering of each pair. Every
finite part has a model on $A$. Interpret $d_a$ by $a$, choose a
member of each of the finitely many pairs mentioned, and use a
fixed element of $A$ for the remaining pair constants. Thus the
theory is consistent.

In any model $\A$, for each $u\in[A]^2$ there would be a unique
$x\in u$ such that $e_u^{\A}=d_x^{\A}$. This would give a choice function on $[A]^2$. Hence
$\ME(L_C)$ fails, and $\Eq(C)$ is noncompact by
Proposition~\ref{prop:equivalence}.
\end{proof}

The distinction can also be seen directly in $\Eq(C)$. Each of
the displayed sentences gives a clopen condition on an equivalence
relation. These conditions have the finite intersection property
and empty intersection.

\Needspace{19\baselineskip}
\subsection*{Unary predicates alone}
Can we separate the two model existence principles without any
constants? We can no longer use equality between two names to express
a choice between two values. Instead we shall use the intersection of
two predicates.

\begin{main}\label{thm:sep}
If $\ZF$ is consistent, it is consistent with $\ZF$ that for some
language $L$ of unary predicates alone, $\CME(L)$ holds and $\ME(L)$
fails. In the same example, adjoining one binary relation to $L$ makes
even the assertion about complete theories fail.
\end{main}
\begin{proof}
Take the same $A$ as in Lemma~\ref{lem:atoms}. Then $\K(A)$ holds
by the injection $a\mapsto\{a\}$ of $A$ into $C_A$. Also $A$
admits no linear order, since the lesser member of each pair would
give a choice function on $[A]^2$.

Use two disjoint families of unary predicates $(P_a)_{a\in A}$ and
$(Q_a)_{a\in A}$, with no constants. The corresponding cube is
$2^A\times 2^A$, which is compact. Thus $\CME(L)$ holds by
Theorem~\ref{thm:local}(i).

For $a,b\in A$ write
\[
 \lambda_{ab}=\exists x\,(P_a(x)\wedge Q_b(x)).
\]
Form a theory saying that the truth values of the $\lambda_{ab}$ give
a strict linear order on $A$. Include $\neg\lambda_{aa}$, the sentence
$\lambda_{ab}\leftrightarrow\neg\lambda_{ba}$ for each $a\ne b$,
and all transitivity implications. Every finite fragment has a model. Linearly order the
finite set of indices mentioned and take a point for each ordered pair
$a<b$, putting that point just in $P_a$ and $Q_b$. Include a dummy
point in no predicate to guarantee nonemptiness. Thus the theory is
consistent by soundness, but any model would linearly order $A$.

Finally, $\K(A\times A)$ fails by the same finite order conditions on
coordinates $(a,b)$ (cf.\ \cite[Beispiel~2.4]{Brunner}). After adjoining one binary relation, $A\times A$
injects into the finite strings of symbols via $(a,b)\mapsto
\pair{P_a,Q_b}$. Theorem~\ref{thm:local}(ii) gives the last assertion.
\end{proof}

The ordering obstruction occurs already in \cite{Earlier}. Compactness
of $2^A$ allows us to compare the two principles in a fixed language.

The same example explains the index set in Theorem~\ref{thm:local}(ii).
Put $J=A\sqcup\omega$. Then $\max\{|J|,\aleph_0\}=|J|$, and
$2^J$ is homeomorphic to the compact space $2^A\times 2^\omega$.
But $A\times A$ embeds in $\words J$ as the sequences of length two
from $A$. Projecting $2^{\words J}$ onto these coordinates gives the
noncompact cube $2^{A\times A}$. Thus $\K(J)$ holds and $\K(\words J)$
fails.

\Needspace{17\baselineskip}
\section{When does restriction preserve the axioms?}\label{sec:transfer}

In a comment on the proof of Theorem~\ref{thm:global}, Andreas
Blass \cite{Blass} suggested isolating the roles of the countable
case and of absoluteness. When does a solution on a larger structure
restrict to a solution on a smaller one, as in the last step of
the main argument in Section~\ref{sec:original}?

We use restriction to pass from countable to arbitrary models, in the
tradition of Mal'tsev \cite{Maltsev}. For finite constraints see
Cowen \cite{Cowen}, and for homomorphisms into a fixed finite structure
see K\'atay, T\'oth and Vidny\'anszky \cite{KTV}.

Let $L\subseteq L'$ be countable languages. We allow relation,
function and constant symbols in $L$. Every symbol in $L'\setminus L$
is a relation symbol. Let $\Theta$ be an $L$-theory and $\Sigma$
an $L'$-theory.

Suppose $\B\models\Theta$ and let $\B'$ be an expansion of $\B$
satisfying $\Sigma$. If $\A\preccurlyeq\B$, we can expand $\A$
by restricting each new relation to tuples from $A$. Must the
resulting expansion $\A'$ also satisfy $\Sigma$?

We say that the \emph{restriction property} holds for $\B$ if the
answer is yes for every such expansion $\B'$ and every
$\A\preccurlyeq\B$. Elementarity here refers to the original
language $L$. We do not require $\A'\preccurlyeq\B'$.

There is an equivalent formulation in terms of elementary embeddings.
Given an elementary $L$-embedding $e:\A\to\B$, restrict the new
relations to the elementary substructure $e[A]$ of $\B$ and
transport them back to $\A$ by $e$. In symbols,
\[
 R^{\A'}(\bar a)\quad\Longleftrightarrow\quad R^{\B'}(e\bar a)
 \qquad(R\in L'\setminus L).
\]
Since $e$ is an isomorphism of $\A'$ onto the restriction to $e[A]$,
the two expansions satisfy the same sentences. Thus we may equally
well ask that $\A'\models\Sigma$ for every such embedding. Ordinary
restriction is the special case in which $e$ is the inclusion.

\Needspace{25\baselineskip}
\subsection*{Two examples with ultrafilters}
First let $\Theta$ describe a Boolean algebra with a distinguished
proper filter $F$. Add a unary predicate $U$, and let $\Sigma$ say
that $U$ is an ultrafilter extending $F$. If $A$ is any subalgebra
of $B$ and $U$ is such an ultrafilter on $B$, then $U\cap A$ is
an ultrafilter on $A$ extending $F\cap A$. Indeed, for each $a\in A$
both $a$ and $a'$ belong to $A$, and $U$ contains exactly one of them.

Now let $\Theta$ describe an infinite Boolean algebra, with no
distinguished filter, and require $U$ to be a \emph{nonprincipal}
ultrafilter. An ultrafilter is principal if and only if it contains
an atom. Thus the extra axiom is
\[
 \forall x\,(\operatorname{Atom}(x)\longrightarrow\neg U(x)),
\]
where $\operatorname{Atom}(x)$ says that $x\ne 0$ and no element lies
strictly between $0$ and $x$. If $\A\preccurlyeq\B$, every atom of
$\A$ is still an atom of $\B$. Hence $U\cap A$ is nonprincipal.

An atom of an arbitrary subalgebra may split in the larger algebra.
Let $E$ and $O$ be the even and odd natural numbers, respectively.
Let $B$ consist of the subsets of $\omega$ whose intersections with
$E$ and $O$ are each finite or cofinite in the corresponding set.
Take the subalgebra
\[
 A=\{X\in B:X\cap E\in\{\emptyset,E\}\}.
\]
Both algebras are countably infinite. The ultrafilter
$U=\{X\in B:E\setminus X\text{ is finite}\}$ contains no singleton
and hence no atom of $B$. But $U\cap A$ consists of the members of
$A$ containing $E$, so it is principal, generated by the atom $E$.
The analogous ultrafilter defined using $O$ remains nonprincipal on $A$.

In the axiom excluding atoms, the quantifier implicit in
$\operatorname{Atom}(x)$ occurs in the old language. The consequent
tests only the new predicate at $x$. This observation generalizes.

\Needspace{11\baselineskip}
\begin{prop}\label{prop:preserve}
In $\ZF$ the following are equivalent.
\begin{enumerate}
\item The restriction property holds for all models of $\Theta$.
\item The restriction property holds for all countable models of $\Theta$.
\item Over $\Theta$, the theory $\Sigma$ is deductively equivalent to a set of
sentences of the form
\[
 \forall\bar x\,(\varphi(\bar x)\longrightarrow\delta(\bar x)),
 \tag{2}\label{eq:relative}
\]
where $\varphi$ is any $L$-formula and $\delta$ is a Boolean combination
of new relation symbols applied to variables from $\bar x$. We allow
truth and falsity as Boolean constants.
\end{enumerate}
\end{prop}
\begin{proof}
For tuples from an elementary $L$-substructure, elementarity
preserves the truth of $\varphi$ in \eqref{eq:relative}. Restricting
the new relations leaves the truth of $\delta$ unchanged.
Thus (iii) implies (i), and (i) implies (ii). Assume (ii).
Let $\Delta$ consist of all sentences of form \eqref{eq:relative}
provable from $\Theta\cup\Sigma$. It remains to show that
$\Theta\cup\Delta$ proves every sentence of $\Sigma$. Otherwise
$\Theta\cup\Delta\cup\{\neg\sigma\}$ is consistent for some
$\sigma\in\Sigma$. By Lemma~\ref{lem:henkin} it has a countable
model $\A'$. Write $\A$ for its $L$-reduct.

Name all elements of $\A$. Adjoin to $\Theta\cup\Sigma$ the elementary
$L$-diagram of $\A$ (all true $L$-sentences with these names) and the
positive and negative atomic facts about the new relations on the named
tuples of $\A'$. If inconsistent, finitely many diagram sentences and
signed facts suffice for a contradiction. Replace the finitely many
names by corresponding variables, obtaining conjunctions $\varphi$
and $\beta$, respectively. Since the names are fresh,
$\forall\bar x\,(\varphi\to\neg\beta)$ belongs to $\Delta$ and fails
in $\A'$, a contradiction.

The enlarged language is countable. By Lemma~\ref{lem:henkin} the
enlarged theory has a countable model. Let $\B'$ be its $L'$-reduct
and $\B$ its $L$-reduct. The names give an elementary embedding
$e:\A\to\B$. By (ii), restricting the new relations to $e[A]$
gives a model of $\Sigma$. By the signed atomic facts, $e$ is an
isomorphism of $\A'$ onto this restriction. Thus $\A'\models\Sigma$,
a contradiction.
\end{proof}

\Needspace{18\baselineskip}
\begin{main}\label{thm:transfer}
Over $\ZF$, $\BPI$ is equivalent to the following principle for all
countable $L\subseteq L'$ and $\Theta,\Sigma$ as above. Suppose every
countable model of $\Theta$ has an expansion satisfying $\Sigma$.
Suppose further that in every such expansion the axioms of $\Sigma$
remain true when we restrict the new relations to any elementary
substructure of the original $L$-model. Then every model of $\Theta$
has an expansion satisfying $\Sigma$.
\end{main}
\begin{proof}
Assume $\BPI$, so all Cantor cubes are compact. Fix $\A\models\Theta$ and put
\[
 X=\{(R,\bar a):R\in L'\setminus L,\ 
                 \bar a\in A^{\operatorname{arity}(R)}\}.
\]
In fact $\K(X)$ suffices for this instance. Use the axioms
\eqref{eq:relative} from Proposition~\ref{prop:preserve}. Whenever
$\A\models\varphi(\bar a)$, impose $\delta(\bar a)$ on the indicated
coordinates of $2^X$.

Take finitely many such demands. List the distinct elements used,
and assert of a tuple of distinct elements that all the corresponding
antecedents hold. The existential closure of
this conjunction is true in $\A$. Together with $\Theta$ it has a
countable model by Lemma~\ref{lem:henkin}. Expand that model by hypothesis. Reading the
new relations on the witnessing tuple gives consistent values for
the finitely many coordinates in question, since the equality pattern
of the tuple was preserved. Thus the demands are finitely satisfiable.
Applying $\K(X)$ gives the expansion of $\A$. By
Theorem~\ref{thm:local}(i), $\K(X)$ is equivalent to model existence
for complete consistent theories in the language with one unary
predicate for each coordinate in $X$ and no other nonlogical symbols.

For the converse, apply the principle to the first ultrafilter example.
Lemma~\ref{lem:count} gives the required expansion in the countable
case. The conclusion is precisely the strong form of the Boolean
Ultrafilter Theorem, equivalent to $\BPI$.
\end{proof}

The countable hypothesis was used in the ground universe. We have
made no assumption that an assertion about all countable models
remains true after forcing.

\Needspace{10\baselineskip}
\subsection*{A second proof of the forward implication of Theorem~\ref{thm:transfer}}
The idea is to expand an elementary extension of the given model and
then restrict the new relations to the model itself. The extension
may be uncountable. We therefore need the implication (ii) $\Rightarrow$
(i) of Proposition~\ref{prop:preserve}. Here is a direct proof in
$\ZF$.

Suppose the restriction property fails for some $\B\models\Theta$.
Then $\B$ has an expansion $\B'\models\Sigma$ whose restriction to
some $\mathcal C\preccurlyeq\B$ violates a sentence $\sigma\in\Sigma$.
Introduce a new unary predicate $P$ to name $C$. Let $\sigma^P$ be
the result of relativizing all quantifiers in $\sigma$ to $P$.

Adjoin to $\Theta\cup\Sigma$ the sentence $\neg\sigma^P$ and axioms
saying that $P$ is nonempty, contains the interpretations of the
constants of $L$, and is closed under the functions of $L$. For each
$L$-formula $\varphi(\bar x,y)$ also adjoin
\[
 \forall\bar x\,\Bigl(\bigwedge_i P(x_i)\longrightarrow
 \bigl(\exists y\,\varphi(\bar x,y)\longrightarrow
 \exists y\,(P(y)\land\varphi(\bar x,y))\bigr)\Bigr).
\]
The resulting theory holds in $\B'$ with $P$ interpreted as $C$.
By Lemma~\ref{lem:henkin} it has a countable model. In this model
$P$ defines an elementary $L$-substructure by the Tarski--Vaught
test. Since only relations were added to $L$, induction on formulas
shows that $\sigma^P$ holds just when $\sigma$ holds in the
restriction to $P$. Thus restriction already fails in a countable
model of $\Theta$. Notice that we have obtained a countable
counterexample without assuming that $\B$ itself has a countable
elementary substructure.

Now assume $\BPI$ and suppose that both hypotheses of
Theorem~\ref{thm:transfer} concerning countable models hold.
Let $\A\models\Theta$. Adjoin the elementary $L$-diagram of $\A$
to $\Theta\cup\Sigma$. Any finite part of the diagram, together
with $\Theta$, has a model, namely $\A$ with the indicated elements
named. Using just these finitely many new names, we obtain a
countable model by Lemma~\ref{lem:henkin}. Expand its $L$-reduct
to satisfy $\Sigma$, keeping the interpretations of these names.
All unused names may denote a single element.

Thus the enlarged theory is finitely satisfiable and hence consistent,
since proofs are finite. By $\BPI$ in the form (iv) of
Section~\ref{sec:intro}, it has a model. Let $\B'$ be its
$L'$-reduct and $\B$ its $L$-reduct. The names give an elementary
embedding of $\A$ into $\B$. By the preceding argument the
restriction property holds for $\B$. Thus the restriction of $\B'$
to the image of $\A$ satisfies $\Sigma$. Transporting the new
relations back to $\A$ gives the desired expansion.

This proof avoids the syntactic characterization in
Proposition~\ref{prop:preserve}. The first proof has the advantage
of showing that $\K(X)$ suffices for the particular model $\A$.

\Needspace{10\baselineskip}
\subsection*{Why every expansion?}
In the second proof we had to restrict the particular expansion
supplied by compactness. Would it suffice if each countable model
of $\Theta$ had \emph{some} expansion satisfying $\Sigma$ whose
restriction to every elementary $L$-substructure also satisfied
$\Sigma$?
The answer is no, even in $\ZFC$.

Let $L$ consist of two unary predicates $S,T$ and constants $b_n$
for $n<\omega$. Let $\Theta$ say that $S$ and $T$ partition the
domain into two infinite sets and that the $b_n$ are distinct
elements of $T$. Let $\Sigma$ say that a new binary relation
is the graph of an injection $S\to T$.

In any countable model, inject $S$ into $\{b_n:n<\omega\}$. Every
substructure contains all the $b_n$, so the restricted graph still
gives an injection from its first sort into its second. Yet if
$S$ and $T$ are disjoint copies of $\pow(\omega)$ and $\omega$,
respectively, with $b_n$ naming the copy of $n$, there is no such
expansion by Cantor's theorem.

\Needspace{11\baselineskip}
Why does Theorem~\ref{thm:transfer} fail to apply?
Let $S$ consist of distinct elements $s_n$ for $n<\omega$, and let
$T$ consist of the named elements and one further element $u$.
Deleting $u$ leaves an elementary $L$-substructure. Indeed, suppose
$u$ witnesses an existential formula with parameters in the smaller
structure. Choose $n$ so that the symbol $b_n$ does not occur in
the formula and its interpretation is not among the parameters.
In the reduct retaining just the finitely many constants in the
formula, interchanging $u$ and $b_n$ is an automorphism fixing the
parameters. Thus $b_n$ is also a witness, and the Tarski--Vaught
test applies.

Deleting $u$ leaves the graph of $s_n\mapsto b_n$ intact.
For the injection given by
\[
 s_0\longmapsto u,\qquad s_{n+1}\longmapsto b_n\quad(n<\omega),
\]
the restricted graph has no value at $s_0$.

\Needspace{7\baselineskip}
\subsection*{Nonprincipal ultrafilters}
In the second ultrafilter example the countable case also follows from
Lemma~\ref{lem:count}. In an infinite Boolean algebra the complements
of the atoms generate a proper filter. Otherwise finitely many atoms
would have join $1$, and every element would be a join of some of
them. Any ultrafilter extending this filter is nonprincipal. Thus
under $\BPI$, Theorem~\ref{thm:transfer} gives a nonprincipal
ultrafilter on every infinite Boolean algebra.

\Needspace{11\baselineskip}
\subsection*{Prime and maximal ideals}
Let $\Theta$ describe a commutative ring with identity and a
distinguished proper ideal $I$ (cf.\ Pierce \cite{Pierce}). Add a
unary predicate $P$, and let $\Sigma$ say that $P$ is a prime ideal
containing $I$. If $A$ is a unital subring of $B$, then $P\cap A$
is a prime ideal of $A$ containing $I\cap A$. For instance, the
condition on products takes the form \eqref{eq:relative}
\[
 \forall x\,y\,z\,\bigl(xy=z\longrightarrow
       (\neg P(z)\lor P(x)\lor P(y))\bigr).
\]
Here the antecedent is quantifier-free.

In a countable ring we can obtain a maximal ideal containing $I$.
Enumerate the elements as $(r_n)_{n<\omega}$. Start with $I_0=I$
and take $I_{n+1}=I_n+(r_n)$ if this ideal is proper, keeping $I_n$
otherwise. The union is proper and maximal, since adjoining any
omitted element already generated the unit ideal at its stage. In
particular the union is prime. Under $\BPI$, Theorem~\ref{thm:transfer}
therefore gives a prime ideal containing $I$ in every such ring.

\Needspace{11\baselineskip}
Why have we passed from maximal ideals to prime ideals?
The intersection of a maximal ideal with an elementary subring need
not be maximal, even when both rings are countable. Add to the elementary
diagram of $(\mathbb Z,(0))$ a predicate $M$ for a maximal ideal containing $I$
and the sentences $\neg M(\bar n)$ for all nonzero integers $n$,
where $\bar n$ names $n$. Every finite fragment is realized in
$\mathbb Z$ by taking $M=(p)$ for a prime $p$ dividing none of the
finitely many specified integers. By Lemma~\ref{lem:henkin} there is
a countable elementary extension in which $M\cap\mathbb Z=(0)$.
This ideal is prime in $\mathbb Z$ but is not maximal. By
Proposition~\ref{prop:preserve}, no set of sentences of the form
\eqref{eq:relative} can express maximality over $\Theta$ for ideals
containing $I$.

The two extension theorems differ in strength over $\ZF$. The prime
ideal theorem just proved is equivalent to $\BPI$. For the converse
simply take Boolean rings. The maximal ideal theorem is equivalent
to the full axiom of choice. Indeed, Zorn's lemma gives a maximal
ideal in every nonzero commutative ring with identity. Applying this
to $R/I$ and taking the inverse image gives a maximal ideal of $R$
containing $I$. Conversely, Hodges \cite{Hodges} proved that even
the existence of a maximal ideal in every unique factorization
domain implies the axiom of choice.

By the theorem of Halpern and L\'evy \cite{HalpernLevy}, if $\ZF$ is
consistent, so is $\ZF+\BPI+\neg\mathsf{AC}$. In every such model
every nonzero commutative ring with identity has a prime ideal, and
every countable such ring has a maximal ideal. Yet some unique
factorization domain has no maximal ideal.

\Needspace{14\baselineskip}
\section*{Acknowledgments and contributions}
I thank Andreas Lietz for asking the question \cite{Lietz}, Andreas
Blass for suggesting that one isolate the roles of countability and
absoluteness \cite{Blass}, and Asaf Karagila for his encouragement.

I first gave Theorem~\ref{thm:global} and its proof in
\cite{Spector}. Sections~\ref{sec:intro} and~\ref{sec:original}
follow that answer and my drafts of June and July 2023. ChatGPT
assisted with the exposition and supplied details of the
formalization in $\ZF$.

ChatGPT developed the unary refinement in Section~\ref{sec:unary},
the fixed-language results in Sections~\ref{sec:cubes}--\ref{sec:binary},
the separation in Theorem~\ref{thm:sep}, and the restriction criterion
and transfer theorem in Section~\ref{sec:transfer}, together with
their proofs. The separation uses the ordering obstruction from
my earlier answer \cite{Earlier}. ChatGPT also supplied the second
proof of the forward implication of Theorem~\ref{thm:transfer} and
the example showing why the restriction hypothesis concerns every
expansion. I used ChatGPT to prepare the manuscript, search the
literature, and check the arguments.

I used Claude Fable and Gemini Neon to audit an earlier version.
Fable suggested the alternative proof of Theorem~\ref{thm:global}
at the end of Section~\ref{sec:unary} and the extension of the
forcing-free construction in Section~\ref{sec:monadic} to languages
with constants. Fable also observed that if $\BPI$ fails, a language
of constants alone suffices to separate the two model existence
principles. ChatGPT developed the fixed-language results for constants
in Propositions~\ref{prop:two}, \ref{prop:equivalence}
and~\ref{prop:separateconstants}. The last of these applies the
results of Brunner and of Brunner, Howard and Rubin discussed at
Lemma~\ref{lem:atoms}.

\clearpage
\newcommand{\mseurl}[1]{\href{#1}{\texttt{#1}}}


\begin{thebibliography}{99}

\bibitem{Behmann}
Heinrich Behmann,
\href{https://doi.org/10.1007/BF01457985}{\emph{Beitr\"age zur Algebra der Logik, insbesondere zum Entscheidungsproblem}},
Math. Ann. \textbf{86} (1922), 163--229.

\bibitem{Blass}
Andreas Blass, \href{https://math.stackexchange.com/questions/4701650/is-every-complete-consistent-theory-satisfiable-in-zf/4717119\#comment9991900_4717119}{Comment on Spector's answer to \emph{Is every complete consistent theory satisfiable in ZF?}},
Mathematics Stack Exchange, June 12, 2023, comment 9991900.

\bibitem{Brunner}
Norbert Brunner, \href{https://doi.org/10.1007/BF02007144}{\emph{Amorphe Potenzen kompakter R\"aume}},
Arch. Math. Logik Grundlag. \textbf{24} (1984), 119--135.

\bibitem{BHR}
Norbert Brunner, Paul Howard, and Jean E. Rubin,
\href{https://doi.org/10.4064/fm-154-2-97-121}{\emph{Choice principles in W\k{e}glorz' models}},
Fund. Math. \textbf{154} (1997), 97--121.

\bibitem{Carreiro}
Facundo Carreiro, Alessandro Facchini, Yde Venema, and Fabio Zanasi,
\href{https://doi.org/10.1007/s00153-021-00797-0}{\emph{Model theory of monadic predicate logic with the infinity quantifier}},
Arch. Math. Logic \textbf{61} (2022), 465--502.

\bibitem{Cowen}
Robert Cowen,
\href{https://rml.tcs.uj.edu.pl/rml-32/cowen.pdf}{\emph{A compactness theorem for infinite constraint satisfaction}},
Rep. Math. Logic \textbf{32} (1998), 97--107.

\bibitem{Grigorieff}
Serge Grigorieff,
\href{https://doi.org/10.2307/1970935}{\emph{Intermediate submodels and generic extensions in set theory}},
Ann. of Math. (2) \textbf{101} (1975), 447--490.

\bibitem{HalpernLevy}
J.~D. Halpern and A. L\'evy,
\href{https://www.ams.org/books/pspum/013.1/0284328}{\emph{The Boolean prime ideal theorem does not imply the axiom of choice}},
in \emph{Axiomatic Set Theory}, Proc. Sympos. Pure Math., vol.~13,
part~I, American Mathematical Society, Providence, RI, 1971, 83--134.

\bibitem{Hodel}
R.~E. Hodel,
\href{https://doi.org/10.1007/s00153-004-0264-9}{\emph{Restricted versions of the Tukey--Teichm\"uller theorem that are equivalent to the Boolean prime ideal theorem}},
Arch. Math. Logic \textbf{44} (2005), 459--472.

\bibitem{Hodges}
Wilfrid Hodges,
\href{https://doi.org/10.1112/jlms/s2-19.2.285}{\emph{Krull implies Zorn}},
J. London Math. Soc. (2) \textbf{19} (1979), 285--287.

\bibitem{JechAC}
Thomas J. Jech, \emph{The Axiom of Choice}, Studies in Logic and the
Foundations of Mathematics, vol.~75, North-Holland, Amsterdam, 1973.

\bibitem{JechST}
Thomas Jech, \href{https://doi.org/10.1007/3-540-44761-X}{\emph{Set Theory}},
the third millennium edition, revised and expanded, Springer Monographs
in Mathematics, Springer-Verlag, Berlin, 2003.

\bibitem{KTV}
Tam\'as K\'atay, L\'aszl\'o M\'arton T\'oth, and Zolt\'an Vidny\'anszky,
\emph{The CSP dichotomy, the axiom of choice, and cyclic polymorphisms},
2023, revised 2024, \href{https://arxiv.org/abs/2310.00514}{arXiv:2310.00514}.

\bibitem{Keremedis}
Kyriakos Keremedis,
\href{https://doi.org/10.4064/ba53-4-1}{\emph{Tychonoff products of two-element sets and some weakenings of the Boolean prime ideal theorem}},
Bull. Polish Acad. Sci. Math. \textbf{53} (2005), 349--359.

\bibitem{KT}
Kyriakos Keremedis and Eleftherios Tachtsis,
\href{https://doi.org/10.2178/jsl/1278682212}{\emph{Products of some special compact spaces and restricted forms of AC}},
J. Symbolic Logic \textbf{75} (2010), 996--1006.

\bibitem{Lietz}
Andreas Lietz, \emph{Is every complete consistent theory satisfiable in ZF?},
Mathematics Stack Exchange, May 18, 2023,
\mseurl{https://math.stackexchange.com/q/4701650}.

\bibitem{Maltsev}
A.~I. Mal'tsev, \href{https://www.mathnet.ru/eng/im3747}{\emph{Model correspondences}},
Izv. Akad. Nauk SSSR Ser. Mat. \textbf{23} (1959), 313--336 (Russian).

\bibitem{Miller}
Arnold W. Miller, \emph{The maximum principle in forcing and the axiom of choice},
2011, \href{https://arxiv.org/abs/1105.5324}{arXiv:1105.5324}.

\bibitem{Mycielski}
Jan Mycielski, \emph{Two remarks on Tychonoff's product theorem},
Bull. Acad. Polon. Sci. S\'er. Sci. Math. Astronom. Phys.
\textbf{12} (1964), 439--441.

\bibitem{Pierce}
David Pierce, \href{https://www.uni-log.org/t5-compactness.html}{\emph{The compactness theorem}},
tutorial abstract, 5th World Congress and School on Universal Logic,
Istanbul, 2015.

\bibitem{ScottKrauss}
Dana Scott and Peter Krauss,
\href{https://doi.org/10.1016/S0049-237X(08)71672-0}{\emph{Assigning probabilities to logical formulas}},
in \emph{Aspects of Inductive Logic} (Jaakko Hintikka and Patrick Suppes,
eds.), North-Holland, Amsterdam, 1966, 219--264.

\bibitem{Earlier}
Mitchell Spector, Earlier answer to \emph{Is every complete consistent
theory satisfiable in ZF?}, Mathematics Stack Exchange, May 22, 2023,
revised June 12, 2023, \mseurl{https://math.stackexchange.com/a/4704145}.

\bibitem{Spector}
Mitchell Spector, Answer to \emph{Is every complete consistent theory
satisfiable in ZF?}, Mathematics Stack Exchange, June 12, 2023,
\mseurl{https://math.stackexchange.com/a/4717119}.

\bibitem{Truss}
John Truss,
\href{https://doi.org/10.4064/fm-84-3-187-208}{\emph{Classes of Dedekind finite cardinals}},
Fund. Math. \textbf{84} (1974), 187--208.

\bibitem{Wernhard}
Christoph Wernhard,
\emph{Heinrich Behmann's contributions to second-order quantifier elimination from the view of computational logic},
Knowledge Representation and Reasoning Report 15-05,
Technische Universit\"at Dresden, 2015,
\href{https://arxiv.org/abs/1712.06868}{arXiv:1712.06868}.

\end{thebibliography}
\end{document}